\documentclass[11pt,reqno]{amsart}
\usepackage[hmargin=1.18in,vmargin=1.02in]{geometry}
\usepackage{amssymb,booktabs,tikz}
\usepackage[expansion=false]{microtype}
\usepackage{xcolor}
\definecolor{ink}{RGB}{19,67,103}
\usepackage[colorlinks=true,allcolors=ink]{hyperref}
\hypersetup{pdftitle={Rigidity of the two Petersen colouring counterexamples of order 52},pdfauthor={Roy van Rijn}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newcommand{\Hb}{\mathcal H_b}
\newcommand{\bd}{\partial}
\title[Rigidity at order 52]{Rigidity of the two Petersen colouring\\
counterexamples of order 52}
\author{Roy van Rijn}
\begin{document}
\begin{abstract}
Goedgebeur and coauthors asked whether their two counterexamples of
order 52 to the Petersen Colouring Conjecture are colourable only by
themselves among connected bridgeless cubic graphs. We prove that every
such colouring is induced by an isomorphism. The census through order 34
and a parity argument confine a possible obstruction to a connected set
of at most 24 source vertices. An exhaustive search leaves three partitions
per graph, each ruled out by two incompatible matchings. In the same
authors' infinite construction we exhibit non-isomorphic colourings
with odd fibres at orders 64, 68, 72 and every even order at least 76.
\end{abstract}
\maketitle

\section{The question}

A cubic graph $H$ \emph{colours} a cubic graph $G$ if there is a map
$f:E(G)\to E(H)$ taking the three edges at each vertex bijectively
onto a star (the three edges at a vertex) of $H$. We call $f$ an
\emph{$H$-colouring} and its values \emph{labels}. Graphs are finite
and loopless. Parallel edges are allowed and count as distinct labels.
Write $P$ for the Petersen graph.

Goedgebeur, Jooken, M\'a\v cajov\'a, Mattiolo, Mazzuoccolo and Ulyanov
gave two graphs of order 52 without a $P$-colouring
\cite[Theorem~6 and the switch following it]{G}. In \cite[\S5.4]{G}
they ask if these graphs belong to the unique inclusion-minimal family
$\Hb$ of connected bridgeless cubic graphs that together colour every
connected bridgeless cubic graph. Throughout, families are taken up
to isomorphism.

\begin{theorem}\label{rigid}
Let $G$ be either graph in Figures~6 and~8 of \cite{G}. For every
connected bridgeless cubic graph $H$, each $H$-colouring of $G$ is
induced by an isomorphism $G\to H$. In particular both graphs belong
to $\Hb$.
\end{theorem}

Ma, Mattiolo, Steffen and Wolf \cite[Theorems~3.4, 3.7 and Corollary~3.8]{M}
reduce the problem to excluding smaller targets. Explicitly, their
Theorem~3.4 says that if no smaller 3-graph colours a class-two
3-graph, then \emph{every} colouring by a connected 3-graph,
of any order, induces an isomorphism on vertices and edges.
Their 3-graphs
are precisely the bridgeless cubic graphs, since the cut of an odd
vertex set has odd size and either side of a bridge has odd order.
Our sources are of class two (chromatic index greater than three), as a proper
three-edge-colouring could be sent to a single star of $P$. A disconnected
target for a connected source can be restricted to one component.

The difficulty is that both ends of a source edge can use the same
target star. We group vertices using each star into a fibre. In a
smallest target all fibres will have odd size. A singleton fibre then
fixes one crossing for each incident label. Consequently a connected
cluster of larger fibres has a connected preimage with few exits.
We can look for this preimage in $G$ without generating any targets.
This leaves open the minimum order of a graph without a
$P$-colouring.

\section{Locating the larger fibres}

Suppose there is a smaller connected bridgeless cubic target $H$ and
choose one of least order. Since colourings compose, $H$ has no
$P$-colouring. We may assume $H$ simple. Three parallel edges would
give a three-edge-colourable component. If $x,y$ are joined twice,
their other neighbours $u,v$ are distinct, since a common neighbour
would have a bridge. Replace the piece by a new edge $uv$. Connectivity
and bridgelessness persist, as cycles through the piece shorten to
cycles through $uv$. The new graph colours $H$ by labelling $ux,yv$
with $uv$, the two parallel edges with the other two labels at $u$,
and all remaining edges with themselves. This contradicts minimality.

We use the computational result of Brinkmann, Goedgebeur, H\"agglund
and Markstr\"om \cite[Observation~8.3]{B} through order 34. Hence
\begin{equation}\label{range}
                    36\le |V(H)|\le 50 .
\end{equation}
Only the weak-snark census is needed. To recall the reduction, a
least counterexample has no two-edge cut. Otherwise close each
shore with an edge, colour the two smaller bridgeless cubic graphs
by $P$, and match the new edge labels by an automorphism. The two
cut edges have distinct ends on each shore, since a shared end would
give a bridge. Similarly, for a nontrivial three-edge cut, contract
each shore in turn and match the ordered stars of the new vertices.
In both constructions every remaining edge stays on a cycle, by
shortening a cycle across the cut. The required symmetries follow
by representing $P$ on the two-subsets of a five-set with disjointness
as adjacency. Permutations act transitively on vertices and the
stabilizer permutes the three neighbours arbitrarily. Thus a least
counterexample is cyclically four-edge-connected and triangle-free
(a triangle would give such a cut, apart from the colourable $K_4$).
Being uncolourable with three colours, it is a weak snark in the sense of \cite[\S2]{B}. The separate assertion
for snarks of order 36 is unnecessary.

Fix an $H$-colouring $f$ of $G$. Since the stars of $H$ are distinct, $f$ induces a map $h:V(G)\to V(H)$.
Write $F_x=h^{-1}(x)$ and $m_x=|F_x|$. For $xy\in E(H)$, the edges
between $F_x$ and $F_y$ all have label $xy$ and form a matching.
Call these edges \emph{crossings}. If there are $c_{xy}$ of them, counting at $F_x$ gives
\begin{equation}\label{parity}
 m_x=c_{xy}+2|\{e\in E(G[F_x]):f(e)=xy\}|.
\end{equation}
Thus $m_x\equiv m_y\pmod 2$ and all sizes have the same parity.

If the sizes are even, at most 26 stars are used. Contract the nonempty
set of unused vertices to one vertex and lift pairs of edges there
as in \cite[Theorem~3.3 and proof of Theorem~3.4, Claim~1]{M}.
This gives a connected 3-graph on the used vertices and at most one
additional vertex. Each lift replaces two edges to distinct neighbours
by the edge joining them. Give both old labels this new value. The
stars at used vertices stay bijective since no lift identifies two
edges at the same neighbour. Edges between unused vertices were
never labels. This would give a target of order at most 27,
contradicting minimality and \eqref{range}.

It follows that every $m_x$ is odd and every $c_{xy}$ is positive
and odd. Put
\[
  a=\sum_{x\in V(H)}(m_x-1)/2=(52-|V(H)|)/2,\qquad 1\le a\le8 .
\]
In particular there are both singleton and larger fibres.

\begin{lemma}\label{region}
For an odd-fibre colouring between connected cubic graphs with simple
target, suppose some fibre is a singleton. Let $D$ be a component of the subgraph
induced by the target vertices with $m_x\ge3$ and put
$S=h^{-1}(V(D))$. Then $G[S]$ is connected. With $d=|V(D)|$,
$n=|S|$, $b=|\bd_G S|$ and $a=\sum_x(m_x-1)/2$, we have
\[
  1\le d\le a,\qquad 3d\le n\le d+2a,\qquad
  1\le b\le d+2,\qquad n\equiv b\equiv d\pmod2 .
\]
\end{lemma}

\begin{proof}
Every edge leaving $D$ goes to a singleton fibre, so has exactly
one crossing by \eqref{parity}. In particular $b=|\bd_H V(D)|$.
Take a component $U$ of $G[S]$. For each internal edge of $D$,
the count \eqref{parity} applies within $U$, since none of its
crossings or internal labelled edges can join different components.
Thus $|U\cap F_x|$ has common parity over $x\in V(D)$. As $S$ is
proper, $U$ has an exit. Counting its label in $U$ gives odd parity.
Now every exit label must occur on a crossing out of $U$. Each has
only one crossing in all of $G$, so there is only one component.
The size bounds follow by counting excess pairs, and the cut bounds
follow from $b=3d-2|E(D)|$ and $|E(D)|\ge d-1$.
\end{proof}

\section{The finite calculation}

\paragraph{Reading the two drawings.}
Orient each arm as the upper arm in Figure~6 of \cite{G}, with its
outer end at the top. In each of the two squares $W$ join consecutive vertices around
the perimeter and opposite side midpoints across the square. The crossing of the two crossbars is unmarked. Use the local
numbers
\[
\begin{array}{ccc}
 2&1&0\\ 7&&5\\4&6&3
\end{array}
\quad\text{(outer)},\qquad
\begin{array}{ccc}
 10&9&8\\15&&13\\12&14&11
\end{array}
\quad\text{(inner)} .
\]
Join $4$ directly to $10$ and join $3$ to $8$ through $16$. Use offsets $0,17,34$
in clockwise order, joining each $16$ to the common vertex $51$.
From each arm join $(0,11)$ to $(2,12)$ in the next arm in that
order. For Figure~8 reverse just the pairing from the second arm
to the third. The resulting graphs have diameters 8 and 7 respectively
and correspond to House of Graphs entries 57278 and 57244
\cite[p.~12, footnote~2]{G}. The supplement gives the vertex
permutations.

\paragraph{Search.}
Apply Lemma~\ref{region} with $a\le8$. Enumerate connected $S$
with $n\le24$ and each $d$ allowed by the displayed bounds using
$a=8$. Partition $S$ into $d$ parts of odd size at least three.
Individual parts may be disconnected. Test the following conditions.
\begin{enumerate}
\item Every vertex outside a part has at most one neighbour in it.
Between adjacent parts the number of edges is odd.
\item For each part, the number of adjacent parts plus the number
of edges from it to $V(G)\setminus S$ is three.
\end{enumerate}
Indeed, crossings for each label form a matching, and simplicity
allows just one label between two fibres. Each exit gives a distinct label, and equation \eqref{parity} ensures all three labels occur.

For each part and each of its three labels, delete the vertices
incident with crossings of that label from the part. The remaining
vertices must admit a perfect matching of internal edges with that
label. Reject the partition if any such remainder has an isolated
vertex. Table~\ref{counts} gives the exhaustive counts.

\begin{table}[ht]
\caption{Connected sets and surviving partitions. The last two columns
apply separately to each graph.}\label{counts}
\centering
\begin{tabular}{rrrrr}
\toprule
$d$ & Sets, Fig.~6 & Sets, Fig.~8 & After (1)--(2) & After isolation test\\
\midrule
1 &0&0&0&0\\
2 &6&6&24&0\\
3 &27&27&36&3\\
4 &48&48&144&0\\
5 &291&279&0&0\\
6 &930&744&0&0\\
7 &3136&2298&0&0\\
8 &7586&5712&0&0\\
\bottomrule
\end{tabular}
\end{table}

\paragraph{Reproducing the enumeration.}
Fix the least vertex of $S$, forbidding smaller vertices. At each
step take the least undecided neighbour of the current set. Include
it or permanently forbid it. Test the set at its creation and after
each inclusion. A connected proper prefix of a desired set always
has a neighbour in the rest of that set, so this gives each connected
set once. Stop growing at size 24 or when more than ten edges already
meet the forbidden set from inside.

For each eligible $d$, list candidate parts of odd size from 3 to
$n-3(d-1)$ satisfying the neighbour condition. If a part of size $m$
has $3-t$ exits, require $0\le t<d$ and between $t$ and $tm$ neighbours
in the rest of $S$, by the matching property. Branch on the part
containing a fixed uncovered vertex. Check odd crossing counts between
chosen parts. If a chosen part has $z$ uncovered neighbours and $w$
parts remain, it can gain between $\min(1,z)$ and $\min(z,w)$
adjacent parts. Discard a branch if this interval cannot give the
required degree. At completion the interval is exact.

A second enumeration
decides membership in vertex order and assigns part numbers in order
of first occurrence. Both give exactly the same surviving partitions.

\paragraph{The conflict.}
The three survivors are exactly the three individual arms, each with parts
\[
 A=\{0,1,2\},\qquad B=\{11,12,14\},\qquad
 C=\{3,4,5,6,7,8,9,10,13,15,16\}.
\]
In $C$ the label leading to the centre requires a matching after
deleting $16$. The two pentagons $(3,5,7,4,6)$ and $(8,9,10,15,13)$
are then joined only by $4\!-\!10$. As both have odd order, that edge
is forced. For the label leading to $A$ delete $5,6,7$ instead.
Now $4$ has only neighbour $10$, forcing the same edge a second time.
The two labels are distinct. This contradiction proves
Theorem~\ref{rigid}.

\section{Odd fibres in the infinite construction}

In \cite[Figure~9 and Theorem~8]{G}, a square $W$ with its four incident external edges is replaced by one
of four poles $M_1,\ldots,M_4$, then further copies of $W$ may be
replaced by $M_1$. Each replacement preserves the set of ordered
boundary labels for $P$-colourings \cite[Lemma~7]{G}. For a colouring back to the smaller graph it suffices to label
the replacement by edges of $W$, fixing its four ports individually.
We call such a map a fold onto $W$.

\begin{proposition}\label{folds}
Starting with either graph of order 52, the construction admits
choices at orders $64,68,72$ and every even order at least $76$
for which a smaller connected bridgeless cubic graph colours the
result with all fibres odd.
\end{proposition}

\begin{proof}
Use the orientation of Figure~9 of \cite{G}. Number a square clockwise
from its upper left corner by $0,\ldots,7$, with ports $i_1,i_2,o_1,o_2$
at $6,0,2,4$. A port denotes the edge to the exterior. We describe
two replacements that can be coloured back to $W$. Keep the exterior
fixed in each case.

\smallskip
\noindent\textit{Two successive $M_1$ replacements.}
The first gives two squares side by side, joined in the two rows,
with the right ports interchanged. Replace the right square in the
same orientation. The two interchanges cancel, leaving three squares
in a row with the original external order. Map the first and third
identically to $W$ and reflect the middle one left to right. At
each join the two facing corners correspond to the same corner of
$W$. Give the joining edge its port label. Every star is now correct
and each vertex of $W$ has three preimages.

\smallskip
\noindent\textit{One $M_3$ replacement.}
Keep the left square fixed as in Figure~\ref{diagram}. The upper and lower paths from it to
the right square each have two intermediate vertices. On the upper
path use, in order, the labels $o_1,12,23$, writing $ij$ for the
edge between $i$ and $j$ in $W$. The first intermediate vertex also
joins the bottom right corner of the right square with label $23$,
and the second carries the external port $o_1$. On the lower path
use $o_2,45,34$, with the extra edge to the top right corner labelled
$34$ and the external port labelled $o_2$.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=8mm,y=8mm,every node/.style={font=\small},
  lab/.style={fill=white,inner sep=1.1pt,text=ink}]
\foreach \x in {0,7}{
 \draw (\x,0) rectangle ++(2,2);
 \draw (\x,1)--++(2,0) (\x+1,0)--++(0,2);
 \foreach \i/\j in {0/0,0/1,0/2,1/0,1/2,2/0,2/1,2/2}
    \fill (\x+\i,\j) circle (1.65pt);
}
\foreach \x/\y/\n/\pos in {0/2/0/above,1/2/1/above,2/2/2/above,2/1/3/right,
                            2/0/4/below,1/0/5/below,0/0/6/below,0/1/7/left}
    \node[\pos] at (\x,\y) {$\n$};
\draw (0,0)--++(-.7,0) node[left] {$i_1$}
      (0,2)--++(-.7,0) node[left] {$i_2$};
\draw (2,2)--node[lab]{$o_1$}(3.5,2)--node[lab]{$12$}(5.4,2)--node[lab]{$23$}(7,2)
      (2,0)--node[lab]{$o_2$}(3.5,0)--node[lab]{$45$}(5.4,0)--node[lab]{$34$}(7,0);
\draw (5.4,2)--++(0,.56) node[right]{$o_1$}
      (5.4,0)--++(0,-.56) node[right]{$o_2$};
\draw (3.5,2) .. controls (5,4.4) and (11.7,3.8) .. node[lab,pos=.72]{$23$}(9,0);
\draw[preaction={draw=white,line width=2.4pt}]
      (3.5,0) .. controls (5,-2.4) and (11.7,-1.8) .. node[lab,pos=.72]{$34$}(9,2);
\fill (9,2) circle (1.65pt);
\foreach \x in {3.5,5.4} \foreach \y in {0,2} \fill (\x,\y) circle (1.65pt);
\end{tikzpicture}
\caption{A fold of $M_3$. The left square gives the target numbering.
The labels on the connecting edges send the two upper intermediate
vertices to $2$ and the two lower ones to $4$. All eight vertices on
the right use the star at $3$.}\label{diagram}
\end{figure}

The upper left and lower right corners of the right square receive $23$ and the
other two receive $34$. Send every vertex of this square to the star
at $3$. In clockwise order from the upper left corner give the rim
the labels
\[
             34,\ 37,\ 23,\ 37,\ 34,\ 37,\ 23,\ 37 .
\]
Give the vertical crossbar $23$ and the horizontal one $34$.
Each star uses all three labels. The fibres of $2,4,3$ have sizes
$3,3,9$ respectively and all others are singletons.

The first construction adds 16 vertices. Apply it to the original
graph or to a member of any even order at least 60 containing $W$,
as supplied by \cite[Theorem~8]{G}. This gives order 68 and all
even orders at least 76. The second adds 12 vertices, giving 64.
For 72, also replace a disjoint original square by $M_1$ in both
source and target. The two disjoint replacements commute, so the
source is obtained by $M_3$ followed by $M_1$ as required.
\end{proof}

The triple square attains $d=a=8$ and $n=24$ in
Lemma~\ref{region}. Thus even the size bounds used at order 52
permit an actual colouring on a larger source. The proposition makes
no assertion about all choices at a given order.

\paragraph{Computational evidence.}
The supplement includes both enumerations, the graph identifications,
and a check of the four-pole boundary sets. It also finds and checks
a $P$-colouring on each of the $27\,205\,766$ weak snarks listed
through order 34 in the House of Graphs census \cite[Table~2]{B}.
Completeness of the census remains an external input.

\paragraph{AI assistance and review.}
ChatGPT (OpenAI) assisted with mathematical arguments, literature checks,
exposition, proof review and verification code.

\end{document}